\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[margin=0.9in]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\DeclareUrlCommand\lean{\urlstyle{tt}}

\newcommand{\file}[1]{\texttt{#1}}
\hypersetup{
  pdftitle={Pair-block closure in the one-isolate case},
  pdfauthor={Aafi Khan Malek},
  hidelinks,
  pdfcreator={LaTeX}}

\title{Pair-block closure in the one-isolate case}
\author{Aafi Khan Malek\\[-2pt]\small Independent researcher, Ahmedabad, India\\[-2pt]\small\href{mailto:aafimalek2032@gmail.com}{aafimalek2032@gmail.com}}
\date{1 December 2026; revised 2 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that a ground-minimal union-closed family of height at most six
with no strict majority, exactly one isolate, and a nonempty forcing
graph has at least fourteen forcing-star centers. The proof uses a pair
design on the centers and bounds subfamilies avoiding two leaves by the
connected components of an associated graph. A Lean formalization proves
the same bound.
\end{abstract}

\textbf{Theorem.} Let \(G\) be a nonempty finite union-closed family of
nonempty finite sets over a fixed ambient type with decidable equality.
Suppose \(G\) contains no strict inclusion chain of seven members and
every point belongs to at most half the members. Suppose also that the
ground of \(G\), the union of its members, has minimum cardinality among
all families over the same ambient type satisfying these conditions.
On the ground, draw \(p\to q\) for distinct points if every member
containing \(p\) also contains \(q\). If this forcing graph has exactly
one isolated vertex and at least one edge, it has at least fourteen
vertices of positive outdegree. Under the minimality hypothesis, these
vertices are the centers of the nontrivial outward stars.

The ordinary union-closed sets conjecture asks for an element occurring
in at least half of the family. The frequency hypothesis here includes
equality, and the theorem bounds the size of the stated minimum-ground
one-isolate case.

Height here counts members in a strict chain of the empty-set-free
family. Tian proves the strict-majority theorem through height four
\cite{tian}. A November preprint claims it through empty-set-free height
five, expressed as height six when a bottom element is included
\cite{aixiv26}. The theorem here concerns families with up to six
nonempty members in a chain, subject to the forcing-graph hypotheses.

\subsection{Preliminaries}\label{preliminaries}

\textbf{Standing hypotheses.} Throughout, \(G\) satisfies the hypotheses
of the theorem: \(G\) is a nonempty union-closed family of nonempty
finite sets with no strict chain of seven members, every point lies in
at most half the members, and the ground \(U=\bigcup G\) has minimum
cardinality among all such families over the same ambient type. Put
\(n=|U|\). In Lean these are \texttt{NoStrictMajority G} and
\texttt{WeakMinimalGround G}, both defined in \file{FranklForcingFiber.lean}.
Each checked declaration below is in namespace
\lean{FranklForcingFiber} unless another namespace is shown. Each one is
pinned at commit \texttt{e2ee55d} and lives in the directory
\file{frankl-height-six/lean}.

\textbf{Definitions.} For points \(x,y\), say \(x\) \emph{forces} \(y\),
written \(x\to y\), if every member containing \(x\) contains \(y\)
(\lean{Forces}); the forcing graph uses \(x\to y\) with \(x\ne y\). Two
distinct points are \emph{twins} in a subfamily \(\mathcal{F}\subseteq G\)
if every member of \(\mathcal{F}\) contains both or neither; for
\(\mathcal{F}=G\) this means \(x\to y\) and \(y\to x\). A \emph{center} is
a point with positive outdegree (the set \texttt{sources G}). A \emph{leaf}
is a point \(x\) with a proper predecessor, that is, some \(p\ne x\) with
\(p\to x\) (\texttt{leaves G}). An \emph{isolate} is a ground point that is
neither a center nor a leaf (\texttt{isolated G}); these are the isolated
vertices of the forcing graph. The \emph{outward star} of a center \(p\)
consists of \(p\) and the points it forces. A star is \emph{twinned} in a
subfamily if its center and each of its leaves are twins there;
\emph{twinning} refers to this property. For \(x\in U\), let \(T_x\) be
the union of the members avoiding \(x\) (\texttt{avoid G x}); we call it
the \emph{one-point avoidance maximum} of \(x\). Since some member avoids
\(x\) and \(G\) is union-closed, \(T_x\in G\) (\lean{avoid_mem_weak}).
The \emph{canonical} members are \(U\) and the sets \(T_v\) for
\(v\in U\); every other member is \emph{noncanonical}.

\textbf{Lemma 1 (outward stars).} Under the standing hypotheses:
(a) no two distinct points are twins in \(G\); (b) there is no forcing
path \(p\to q\to r\) through three distinct points; (c) no point is
forced by two distinct points other than itself. Consequently the
forcing graph is a vertex-disjoint union of outward stars and isolated
vertices: no center is a leaf, and every leaf has exactly one center.

\emph{Checked declarations} (\file{FranklForcingFiber.lean}):
(a) is \lean{weakMinimalGround_separated}, which gives
\texttt{Separated G}; (b) is \lean{noThreeForcingChain_of_separated},
applied with (a); (c) is
\lean{weakMinimalGround_unique_proper_predecessor}. The predicate
\texttt{OutwardStars G} is the conjunction of (b) and (c). The theorem
\lean{exists_forcing_star_reduction} combines the three facts: every
family \(G\) with \texttt{NoStrictMajority G} yields a family \(H\) with
\texttt{NoStrictMajority H}, \texttt{Separated H} and
\texttt{OutwardStars H}.

\emph{Proof sketch, following the Lean proofs.} (a) If \(x\ne y\) were
twins, deleting \(x\) from every member would be injective and would give
a family satisfying all hypotheses on the smaller ground
\(U\setminus\{x\}\). By (a), a proper arrow \(x\to y\) gives \(x\) smaller
frequency than \(y\). Three facts are used next. (i) A point \(y\) lies
outside \(T_x\) exactly when \(y\to x\) (\lean{notMem_avoid_iff_forces}).
(ii) If \(T\subset D\subset E\subset F\subset H\) is a strict chain in
\(G\), at most \(|T|+1\) members lie inside \(T\). Those members form a
union-closed family of height at most two with top \(T\)
(\lean{FranklFiberHeightSix.card_subsets_le_of_four_extensions}).
(iii) Call a point \emph{terminal} if it forces no other point. For
distinct terminal \(s,t\), the set \(U\) and the \(n-2\) distinct maxima
\(T_v\), \(v\notin\{s,t\}\), contain both \(s\) and \(t\). Since \(s\) and
\(t\) each lie in at most half the members, at least \(n-1\) members avoid
both (\lean{terminal_pair_avoidance_card}).

For (b), let \(p\to q\to r\) be distinct. Pick a terminal \(s\) with
\(r\to s\), a point of largest frequency forced by \(r\). Then \(p\to s\)
and \(q\to s\). Pick a terminal \(t\in T_s\), a point of largest frequency
in \(T_s\). Let \(T\) be the union of the members avoiding \(s\) and \(t\).
It omits \(s,t,p,q\), and \(T\subset T_s\subset T_q\subset T_p\subset U\)
is strict, so (ii) allows at most \(n-3\) members inside \(T\). This
contradicts (iii). For (c), let \(p\to s\) and \(q\to s\) with
\(p,q,s\) distinct. Then \(s\) is terminal by (b). Minimality makes the
deletion of \(s\) non-injective, which yields \(T_s\cup\{s\}\in G\)
(\lean{weak_canonical_coordinate_edge}), and \(T_p=U\setminus\{p\}\) by (b)
(\lean{coSingleton_of_outgoing}). With \(t\) and \(T\) as before, \(T\)
omits \(s,t,p\), and
\(T\subset T_s\subset T_s\cup\{s\}\subset U\setminus\{p\}\subset U\) is
strict because \(q\notin T_s\cup\{s\}\). Now (ii) allows at most \(n-2\)
members inside \(T\), again contradicting (iii)
(\lean{terminal_avoider_noFourChain}).

\textbf{Corollary 2 (one-point maxima).} For \(x\in U\),
\(T_x=U\setminus(\{x\}\cup\{y: y\to x\})\). Hence \(T_x=U\setminus\{x\}\)
when \(x\) is a center or an isolate, and \(T_x=U\setminus\{x,c\}\) when
\(x\) is a leaf with center \(c\). Every one-point maximum omits at most
two points, and distinct points have distinct maxima.

\emph{Proof.} The formula is (i). A center or an isolate has no proper
predecessor by Lemma 1(b) and by definition, respectively, and a leaf
has exactly one by Lemma 1(c). Distinctness follows from (i) and Lemma
1(a). \emph{Checked:} \lean{avoid_eq_coPair_of_edge} (the leaf case),
\lean{coSingleton_of_outgoing} (the center case) and
\lean{avoid_injOn_ground}, all in \file{FranklForcingFiber.lean};
\lean{isolated_coSingleton_mem} (the isolate case) in
\file{FranklTerminalPairGeometry.lean}.

\subsection{Checked results used in the
proof}\label{checked-results-used-in-the-proof}

Each statement below assumes the standing hypotheses. Write
\(F(s,t)\) for the subfamily of members avoiding both \(s\) and \(t\)
(\texttt{avoidBoth G s t}), and \(T(s,t)\) for its union.

\textbf{C1 (one isolate, at least nine centers).} If there is exactly one
isolate and at least one center, then there are at least nine centers.
\lean{one_isolate_nonzero_sources_ge_nine},
\file{FranklOneIsolateSmallSources.lean}.

\textbf{C2 (multi-leaf stars).} Let \(p\ne q\) be ground points, and
suppose \(p\to s\), \(p\to u\) and \(q\to t\), where \(s\ne u\),
\(p\notin\{s,u\}\) and \(q\ne t\). Then there are at least four isolates.
\lean{multileaf_center_four_isolated}, \file{FranklWitnessMultiLeaf.lean}.

\textbf{C3 (unit stars).} Let \(p\ne q\) be ground points with
\(p\to s\), \(q\to t\), \(p\ne s\) and \(q\ne t\). Every member avoiding
\(s\) contains \(q\) if and only if it contains \(t\).
\lean{local_twins_across_stars}, \file{FranklForcingFiber.lean}.

\textbf{C4 (pair exchange).} Let \(p,q,r\) be ground points with
\(p\ne q\) and \(p\ne r\), and let \(p\to s\), \(q\to t\) and \(r\to v\)
be proper arrows. If \(v\notin T(s,t)\), then \(T(s,t)=T(s,v)\).
\lean{cross_pair_top_exchange}, \file{FranklTerminalPairGeometry.lean}.

\textbf{C5 (pair design).} For a center \(a\), let \(\ell_a\) be its
chosen leaf (\texttt{starLeaf G a}). For distinct centers \(a,b\), let
\(B_{ab}\) be the set of centers \(c\) with \(\ell_c\notin
T(\ell_a,\ell_b)\). The distinct sets
\(B_{ab}\) form a pair design on the centers: every block is a set of at
least two centers, and every two distinct centers lie in exactly one
block. \lean{starBlocks_pairDesign}, \file{FranklOmittedStarBlocks.lean};
the design predicate is \lean{FranklBlockIncidence.PairDesign} in
\file{FranklBlockIncidence.lean}.

\textbf{C6 (source--isolate witnesses).} If \(z\) is the unique isolate,
then \(U\setminus\{p,z\}\in G\) for every center \(p\).
\lean{source_isolate_coPair_of_unique_isolate},
\file{FranklSharedIsolate.lean}. These \(k\) members are distinct. Each
contains every leaf, and each differs from \(U\) and from every \(T_v\),
so each is noncanonical. The theorem
\lean{one_isolate_leaf_pair_avoidance_extra}
(\file{FranklOneIsolateCounting.lean}) proves these properties. It
concludes that \(n+k\le|F(s,t)|+1\) for distinct leaves \(s,t\). The
general counting form is
\lean{terminal_pair_avoidance_extra_noncanonical}
(\file{FranklOneIsolateCounting.lean}). Let \(s\ne t\) be terminal, and
let \(R\) be a set of noncanonical members containing \(s\) and \(t\).
Then \(n+|R|\le|F(s,t)|+1\). In the checked chain, the lower bound in
(1) below is \lean{leaf_pair_count_with_blocks}
(\file{FranklBlockWitnesses.lean}). For distinct centers \(p,q\) it
states \(n+k+W(p,q)\le|F(\ell_p,\ell_q)|+1\). It applies
\lean{terminal_pair_avoidance_extra_noncanonical} to the source
witnesses and to the block maxima. The source witnesses are
\lean{sourceWitnessTop} with \lean{sourceWitnessTop_spec},
\lean{sourceWitnessTop_injOn} and \lean{sourceWitnessTop_ne_avoid}, all
in \file{FranklWitnessCounting.lean}. The witness for \(p\) is the union
of the members avoiding both \(p\) and an isolate \(x\) chosen by
\lean{source_has_isolated_witness} (\file{FranklSharedIsolate.lean}).
With a unique isolate \(z\), necessarily \(x=z\), and the proof of
\lean{source_isolate_coPair_of_unique_isolate} identifies this union as
\(U\setminus\{p,z\}\).

\textbf{C7 (upper bound, height and closure).} For distinct centers
\(a,b\), \(|F(\ell_a,\ell_b)|\le 1+m+\binom m2\) with
\(m=|\text{isolates}|+k-|B_{ab}|\). This is the theorem
\lean{cross_pair_actual_upper_of_omitted} in the file
\file{FranklOmittedStarBlocks.lean}. Its height step is the theorem
\lean{cross_pair_noFourChain} in \file{FranklCrossStarPair.lean}, which
also contains \lean{cross_pair_compress_noFourChain}. Its
Sauer--Shelah step is \lean{FranklHeightThreeSauer.card_le} in
\file{FranklHeightThreeSauer.lean}. The closure step below is
formalized in \file{FranklBlockClosureEncoding.lean} by two theorems:
\lean{compressed_pair_signatures_eq_of_blockLink} and
\lean{pair_fiber_card_le_pow_block_signatures}.

\subsection{Reduction to a design and a fiber
bound}\label{reduction-to-a-design-and-a-fiber-bound}

Let \(K\) be the set of star centers, \(k=|K|\), and \(z\) the isolated
point. The checked one-isolate result C1 gives \(k\ge 9\). Each star has
one leaf: otherwise the checked multi-leaf theorem C2, using a different
center, would give at least four isolates. By Lemma 1 the ground splits
into \(k\) centers, \(k\) leaves and \(z\), so it has \(n=2k+1\) points.
In particular \(\ell_p\) is the unique leaf of the center \(p\).

For distinct \(p,q\in K\), let \(\mathcal{F}_{pq}=F(\ell_p,\ell_q)\) be
the family avoiding the two leaves, and let \(T_{pq}=T(\ell_p,\ell_q)\) be
its largest member. In this fiber, every star is present or absent as a
unit. This is C3: each star other than those of \(p\) and \(q\) is
twinned in \(\mathcal{F}_{pq}\). Applied with the roles of \(p\) and
\(q\) exchanged, C3 also shows that \(p\) and \(q\) lie in no member of
\(\mathcal{F}_{pq}\). Let \(B_{pq}\) be the set of centers whose stars are
absent from \(T_{pq}\).

The checked pair-exchange lemma C4 gives \(T_{pq}=T_{pr}\) whenever
\(r\in B_{pq}\setminus\{p\}\). For any distinct \(r,s\in B_{pq}\), first
exchange at \(p\) to use \(r\), then at \(r\) to use \(s\) (if either is
\(p\), one exchange suffices). Therefore \(T_{rs}=T_{pq}\). The distinct
sets \(B_{pq}\) form a collection \(\mathcal{B}\) of blocks: each pair
appears in exactly one block, and distinct blocks meet in at most one
center (C5). Since equal blocks contain a common pair, different maxima
have different blocks.

Let \(W(p,q)\) count blocks containing neither \(p\) nor \(q\), and put
\(H(m)=1+m+\binom m2\). The following two-sided bound will be used:

\[
 3k+W(p,q) \le |\mathcal{F}_{pq}| \le H(k+1-|B_{pq}|).
 \tag{1}
\]

For the upper bound, compress each surviving star to one coordinate,
retaining the isolate if present. By C3, compression is injective on
\(\mathcal{F}_{pq}\) and reflects inclusion, so a strict chain of
compressed sets lifts to a strict chain in \(\mathcal{F}_{pq}\). The family
\(\mathcal{F}_{pq}\) has height at most three. Indeed, let
\(A_1\subset A_2\subset A_3\subset A_4\) be a strict chain in
\(\mathcal{F}_{pq}\). The set \(A_4\) avoids \(\ell_q\) and therefore
\(q\), and it misses \(\ell_p\in U\setminus\{q,\ell_q\}\). By Corollary 2,
\(U\setminus\{q,\ell_q\}=T_{\ell_q}\) and \(U\setminus\{q\}=T_q\) are
members, and
\(A_4\subset U\setminus\{q,\ell_q\}\subset U\setminus\{q\}\subset U\)
extends the chain to a strict chain of seven members of \(G\), which is
impossible. Hence the compressed family is union-closed of height at
most three, with support of size at most \(k+1-|B_{pq}|\). It cannot
shatter three coordinates because taking cumulative unions of witnesses
for the empty trace and the three singleton traces would give a strict
chain of four members. The Sauer--Shelah lemma \cite{sauer,shelah} gives
the stated bound \(H\). For the lower bound, the full ground and all
one-point avoidance maxima except those for the two prescribed leaves
supply \(n-1=2k\) distinct both-containing members. A leaf forces no
other point, so by Corollary 2 these maxima contain both leaves, and they
are distinct. A further \(k\) are the distinct complements
\(U\setminus\{p,z\}\) of a center and \(z\). These are noncanonical by
the checked source--isolate witness lemma C6. Finally each block disjoint
from \(\{p,q\}\) gives its own both-containing maximum, omitting at
least four points and hence distinct from those earlier members. The
one-point maxima omit at most two points by Corollary 2. Each
leaf has frequency at most half, so there are at least as many
neither-containing as both-containing members.

\subsection{Two elementary bounds}\label{two-elementary-bounds}

\textbf{Incidences.} Suppose all blocks have size at most \(r\). For an
outside vertex \(v\in K\setminus\{p,q\}\), its block through \(p\) and
its block through \(q\) can account for at most \(2(r-2)\) other outside
vertices altogether. Hence at least \(k-3-2(r-2)\) of its outside
partners use blocks disjoint from \(\{p,q\}\). A counted block through
\(v\) has at most \(r-1\) such partners. Consequently, for every
positive integer \(d\) such that

\[
   (r-1)(d-1)<k-3-2(r-2),
\]

double-counting incidences with the \(k-2\) outside vertices gives
\(rW(p,q)\ge (k-2)d\).

\textbf{Closure.} Fix a block \(B\), and form a simple graph on
\(K\setminus B\), with edge \(uv\) exactly when the block of \(u,v\)
meets \(B\). Any member \(A\) avoiding a pair from \(B\) omits all stars
of \(B\). Write \(L(A)\) for the stars it omits. In general if
\(r,s\in L(A)\) are distinct, then \(A\subseteq T_{rs}\) and
\(B_{rs}\subseteq L(A)\). In particular, if \(uv\) is a graph edge and
\(u\in L(A)\), use the pair consisting of \(u\) and the unique point of
\(B\) in \(B_{uv}\) to conclude \(v\in L(A)\). Thus \(L(A)\setminus B\)
is a union of connected components. By twinning (C3), \(A\) is determined by
these components and the isolate bit. If the graph has \(c\) components,
\(|\mathcal{F}_{pq}|\le 2^{c+1}\) for any pair in \(B\). Whenever we use
this closure bound below, \(3k>32\). It suffices to find a block with
\(c\le 4\).

For a fixed \(b\in B\), its other incident blocks partition the
\(h=k-|B|\) outsiders into groups, with \(g_b\) groups. Those groups
yield \(E_b=\sum_S\binom{|S|}{2}\) link edges, and \(g_b\ge h-E_b\).
Each graph edge is counted at just one \(b\); write \(E=\sum_b E_b\).
For distinct \(p,q\in B\), the groups at each remaining \(b\) give
\(g_b\) distinct blocks that avoid \(p,q\). The other such blocks are
disjoint from \(B\); they cover the \(\binom h2-E\) outside pairs not in
the graph. When all blocks have size at most \(r\), this proves

\[
 W(p,q)\ge \sum_{b\in B\setminus\{p,q\}}(h-E_b)
           +\left\lceil\frac{\binom h2-E}{\binom r2}\right\rceil .
 \tag{2}
\]

For graphs on eight and nine vertices, respectively, five or more
components imply at most six and ten edges. Indeed, the total excess of
component sizes over one is at most three or four, and concentrating it
in one component maximizes the sum of the clique edge bounds.

\subsection{Excluding nine and ten}\label{excluding-nine-and-ten}

By (1) with \(W\ge 0\), every block has size at most three. The
incidence bound with \(r=3,d=2\) at nine, and \(r=3,d=3\) at ten, yields
\(W\ge 5,8\) respectively. This raises the lower bound to \(32,38\);
those numbers exceed \(H(k-2)=29,37\) respectively. Therefore all blocks
are pairs (and the isolate must survive in every pair maximum). Now
\(W=\binom{k-2}{2}\), and the bounds (1) are inconsistent: \(48>37\) at
nine, \(58>46\) at ten.

\subsection{Reducing eleven, twelve and thirteen to blocks of size at
most
three}\label{reducing-eleven-twelve-and-thirteen-to-blocks-of-size-at-most-three}

At eleven, (1) with \(W\ge 0\) leaves size at most four. With
\(r=4,d=2\) the incidence bound gives \(W\ge 5\), so
\(3k+W\ge 38>H(8)=37\), excluding size four.

At twelve, (1) with \(W\ge 0\) leaves size at most five. With
\(r=5,d=1\) the incidence bound gives \(W\ge 2\), so
\(3k+W\ge 38>H(8)=37\), excluding size five. If a block of size four
remains, it has eight outsiders. If \(E\ge 7\), closure gives the
contradiction. If \(E\le 6\), for any pair in the block (2) gives
\(W\ge 16-6+\lceil 22/6\rceil=14\), but (1) gives \(W\le H(9)-36=10\).

At thirteen, (1) with \(W\ge 0\) leaves size at most five. A block of
size five has eight outsiders. If \(E\ge 7\), use closure; otherwise (2)
gives \(W\ge 24-6+\lceil 22/10\rceil=21\), but (1) gives
\(W\le H(9)-39=7\). A remaining size-four block has nine outsiders. If
\(E\ge 11\), use closure. Otherwise the two centers \(b,c\) with the
smallest link-edge counts satisfy \(E_b+E_c\le 5\). Use the
complementary pair \(p,q\) in (2) with \(r=4\):
\(W\ge 18-5+\lceil 26/6\rceil=18\), but (1) gives \(W\le H(10)-39=17\).

\subsection{Finishing the three triple-block
cases}\label{finishing-the-three-triple-block-cases}

Suppose now \(k\in\{11,12,13\}\) and all blocks are pairs or triples. If
all blocks are pairs, \(W=\binom{k-2}{2}\) gives lower bounds
\(69,81,94\), exceeding the respective \(H(k-1)=56,67,79\). Let \(t>0\)
be the number of triple blocks and \(d_v\) the number using \(v\). Then
there are \(\binom k2-2t\) blocks in total and \(k-1-d_v\) through
\(v\). Inclusion--exclusion gives

\[
 W(p,q)=\binom{k-2}{2}-2t+d_p+d_q.
\]

For every pair in a triple, (1) gives \(W(p,q)\le U:=H(k-2)-3k\).
Summing over the \(3t\) different pairs in triples gives

\[
 2\sum_v d_v^2 \le 3t\left(2t+U-\binom{k-2}{2}\right).
\]

By Cauchy--Schwarz and \(\sum_v d_v=3t\), the left side is at least
\(18t^2/k\). This forces \(t\ge 16,17,18\) at eleven, twelve and
thirteen, respectively. Also
\(\sum_v d_v^2=\sum_{B:\,|B|=3}\sum_{b\in B}d_b\), so some triple block
has degree-sum at least \(\lceil 9t/k\rceil\). Its link graph has at
least \(\lceil 9t/k\rceil-3=11,10,10\) edges, respectively, from the
triples other than \(B\) meeting it. Edges from one fixed \(b\) are a
matching, so maximum degree is at most three.

For eight outsiders, eleven edges force at most four components. For
nine outsiders, if there are at least five components, their total
excess over one is at most four. For ten outsiders, it is at most five.
A degree-at-most-three component of size \(s=1,2,\dots,6\) has edge
bound \(0,1,3,6,7,9\), respectively, using the minimum of the clique and
degree-sum bounds. With excess at most four or five, these bounds sum to
at most seven or nine, respectively: each is at most \(2(s-1)\), and
equality at positive excess requires \(s=4\), so equality at total
excess four or five is impossible. In both cases ten edges force at most
four components. Closure now gives at most 32 pair-avoiding members,
contradicting \(3k\ge 33\). This finishes the written exclusion through
thirteen.

\subsection{Reproducibility}\label{reproducibility}

The Lean theorem is in namespace \texttt{FranklForcingFiber}:

\texttt{one\_isolate\_nonzero\_sources\_ge\_fourteen}

All cited Lean sources are pinned at commit
\texttt{e2ee55d790778fe261480552c915b08ca0701bab}.
The final declaration's archived \texttt{\#print axioms} output lists only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The replay guide pins the entire local Lean import closure, Lean and
Mathlib versions, and the axiom transcript. It also gives commands for
two independent arithmetic checks of the written argument. The guide
was added after the pinned commit, so it is linked at commit
\texttt{db7eb4644423e674888b7998de2c4da2bdf102d2}.

The pinned sources do not pass the strict replay unmodified. The strict
replay compiles each module with warnings treated as errors
(\texttt{-DwarningAsError=true}). In \file{FranklFewIsolates.lean}, the
declaration \lean{unique_source_all_nonisolates_present} has an unused
hypothesis binder \texttt{hp}, and the linter reports it. The project
notes at the pinned commit record this lint as a warning. The strict
replay therefore compiles a staged copy of that one module, with
\texttt{hp} renamed to \texttt{\_hp}. The proposition and proof body are
unchanged, and the other 36 modules are compiled exactly as pinned. The
recorded strict replay on Lean v4.36.0 then succeeds, and both final
axiom reports list only the three standard axioms.

\href{https://github.com/Aafimalek/novel-discoveries/blob/e2ee55d790778fe261480552c915b08ca0701bab/frankl-height-six/lean/FranklExcludeThirteenStars.lean}{Lean source}
\(\cdot\)
\href{https://github.com/Aafimalek/novel-discoveries/tree/e2ee55d790778fe261480552c915b08ca0701bab/frankl-height-six/lean}{All Lean sources}
\(\cdot\)
\href{https://github.com/Aafimalek/novel-discoveries/blob/e2ee55d790778fe261480552c915b08ca0701bab/frankl-height-six/logs/FranklExcludeThirteenStars.log}{Archived axiom audit}
\(\cdot\)
\href{https://github.com/Aafimalek/novel-discoveries/tree/db7eb4644423e674888b7998de2c4da2bdf102d2/frankl-height-six/paper}{Replay guide}.

\textbf{AI authorship.} This note is AI-authored. AI systems (ChatGPT and
OpenAI Codex) produced the mathematical argument, the Lean formalization
and the text of the note. Claude (Anthropic) prepared the presentation
changes in the revision of 2 December 2026: the preliminaries, the list
of checked results and the height argument in (1). The author directed
the project and checked the results.

\end{document}